\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp local recovery of a tail coefficient from finitely many critical-value gaps},pdfauthor={Atsuo Sadahiro},pdfsubject={Local stability for a one-sided critical sequence},pdfkeywords={entire functions, critical values, inverse problems, stability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\bn}[1]{\left\|#1\right\|_{[N]}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\sI}{\mathcal I}
\newcommand{\cA}{\mathcal A}

\newcommand{\cE}{\mathcal E}
\DeclareMathOperator{\Res}{Res}
\allowdisplaybreaks
\title{\vspace{-12mm}Sharp local recovery of a tail coefficient\\from finitely many critical-value gaps}
\author{Atsuo Sadahiro}
\date{\small 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the recovery of $b$ in a sequence of critical positions $w_j=j^{2/3}-h+bj^{-2/3}+O(j^{-4/3})$ from finitely many critical-value gaps. The derivative is a real genus-one product times an exponential. We observe $m$ consecutive gap ratios relative to the first gap and one normalized left asymptotic gap. With a uniform remainder bound, two node bounds and strict slack at the equal-gap reference, the largest deviation of $b$ compatible with logarithmic tolerance $\eta$ has order $(\eta+m^{-1})^{2/3}$. This holds for both maximum error and the largest root-mean-square error over initial segments. Using only the full-record RMS can destroy consistency. We quantify the worst loss for arbitrary sets of prefix lengths containing the final length and show that logarithmically many checks are necessary and sufficient in order to retain the rate with a suitable choice of lengths. With $s$ predetermined prefix checks including the full length, the optimal worst loss factor relative to the full-prefix rate is of order $m^{1/(3s)}$. The proof combines cancellation on dyadic blocks with a perturbation that preserves an initial block of critical values exactly.
\end{abstract}

\section{The observation problem}

Critical values determine certain real entire functions up to changes of variable. This qualitative statement leaves a quantitative question. If the first several critical-value gaps agree exactly, how much can a coefficient at infinity still vary? We consider a sequence with decreasing spacing and a prescribed leading scale. Even perfect finite data leave an algebraic uncertainty.

The closest finite-dimensional observation map is the one in
Douady--Sentenac \cite[Appendix A, Proposition]{DS}. For a centered
monic polynomial with simple real roots, the integrals of its absolute
value between consecutive roots form global smooth coordinates.
These are exactly the absolute critical-value gaps of its primitive.
Dougherty and McCammond \cite{DM} compute Jacobian determinants for
polynomial critical-value maps, including prescribed multiplicities.
Here the derivative has infinitely many zeros. We observe only a
finite list of normalized gaps and a left asymptotic gap, and ask
for the range of one coefficient in the tail of the critical positions.

For the reference we use the Laguerre--P\'olya formulation in
\cite[Theorem 2 and the following statement]{EY}. Our infinite-data
uniqueness lemma applies the MacLane--Vinberg classification of
primitives by augmented critical sequences \cite[pp.~1--2]{E}.
That classification provides no rate in the number of gaps used.
Semmler \cite[Theorem 6]{Sem} characterizes complete interpolating
sequences via two-sided alternating critical values and a discrete
Muckenhoupt condition on their squares. Kargaev and Korotyaev
\cite[Theorem 1.1]{KK} compare norms of slit heights and gap lengths
for separated slit bases. Those bases are in the conformal parameter
plane and should not be identified with our critical positions. Our
data are logarithms of ratios of successive absolute gaps to the first
one, and our target is a scalar rather than a sequence norm.

Write $Y_j=j^{2/3}$ and $E(z)=(1-z)e^z$. A candidate $\theta$ consists of $c\in\R$ and $0=w_0<w_1<\cdots$. For a fixed integer $J\ge1$, $K>0$, distinct $r,s\ge J$ and finite $U_r,U_s$, impose
\begin{equation}\label{tail}
 |w_j-Y_j+h-b/Y_j|\le K/Y_j^2\quad(j\ge J),\qquad w_r\le U_r,\quad w_s\le U_s.
\end{equation}
The real constants $h,b$ may depend on $\theta$ and are unique by successive limits. Denote this class by $\cA$. Define
\[
 P(z)=ze^{cz}\prod_{j\ge1} E(z/w_j),\quad
 A_i=\int_{w_i}^{w_{i+1}}|P(x)|\,\dd x,\quad A_-=\int_{-\infty}^0|P(x)|\,\dd x.
\]
The product converges locally uniformly. On the negative ray, factors with $t\le w_j\le2t$ give $|P(-t)|\le t\exp(|c|t-c_0t^{3/2})$ for large $t$ and some $c_0>0$. Each gap is positive and finite. Set
\[
 z_-=\log(2A_-/A_0),\qquad z_i=\log(A_i/A_0)\quad (i\ge0).
\]
Thus $z_0=0$. In particular, the two node bounds do not give the observer any exact positions. For the primitive $1-2\int_0^z P(u)\,\dd u/A_0$, the first absolute gap is two. The factor of two in $z_-$ makes the left gap equal to one at zero data. We use three errors for the same $m+1$ observations,
\begin{align*}
 \rho_m&=\max\{|z_-|,\max_{1\le i\le m}|z_i|\},\\
 R_m&=\max\{|z_-|,\max_{1\le k\le m}(k^{-1}\textstyle\sum_{i=1}^k z_i^2)^{1/2}\},\\
 G_m&=\max\{|z_-|,(m^{-1}\textstyle\sum_{i=1}^m z_i^2)^{1/2}\}.
\end{align*}
The reference $\theta_*$ has every observation zero. We construct it below and use stars for its coefficients. Choose the class to contain it. For a lower bound assume strict slack in both node bounds and in the supremum of $Y_j^2$ times the absolute remainder in \eqref{tail}.

\begin{theorem}\label{main}
For $\cE_m=\rho_m$ or $R_m$, put
\[
 \omega_m(\eta)=\sup\{|b-b_*|:\theta\in\cA,\ \cE_m\le\eta\}.
\]
There are $C_1,C_2,\eta_0>0$ and an integer $m_0$ depending only on the class such that, for $m\ge m_0$ and $0\le\eta\le\eta_0$, the following bounds hold, with $c_1>0$ under strict slack and $c_1=0$ otherwise.
\begin{equation}\label{rate}
 c_1(\eta+m^{-1})^{2/3}\le\omega_m(\eta)\le C_1(\eta+m^{-1})^{2/3}.
\end{equation}
On the same set $|h-h_*|\le C_2(\eta+m^{-1})$. Under strict slack there is a fixed candidate with $b\ne b_*$ and $G_m=O(m^{-1/2})$.
\end{theorem}

Constants may depend on the fixed class. The result concerns data centered at zero in logarithmic coordinates. Given these data and tolerance $\eta$, the smallest worst absolute error is half the diameter of the possible $b$ values. This lies between $\omega_m/2$ and $\omega_m$ since $b_*$ is admissible. The center of the smallest enclosing interval is an optimal decision for this conditional problem. We make no assertion about the modulus at arbitrary data. For $\eta=0$ the lower bound has a direct interpretation. Two admissible candidates can produce identical observed ratios while their coefficients differ by a constant times $m^{-2/3}$.

\paragraph{Where the exponent comes from.}
After translating away the constant term, the displacement on indices of size $N$ has leading size $|b-b_*|N^{-2/3}$. An inverse estimate bounds its root-mean-square size by a data error times $N^{-1/3}$. Balancing this against the allowed $N^{-4/3}$ remainder gives the exponent in \eqref{rate}. The inverse estimate first uses all blocks. To pass to a finite record we estimate the missing blocks in the opposite direction and control the exponential factor in the derivative. A separate construction then varies the coefficient while keeping the observed gaps fixed.

\paragraph{Proof dependencies.}
Lemma~\ref{ref} supplies the reference. Lemmas~\ref{rigid} and
\ref{compact} justify the smallness used for absorption in
Proposition~\ref{inverse}. Lemma~\ref{forward} uses the elementary
coefficient estimate \eqref{B}, independently of that proposition.
The two estimates give the upper bound. Proposition~\ref{deform}
uses the reference directly and requires slack for class membership.
Theorem~\ref{schedule} uses both the upper bound and this construction.
The appendix refinement \eqref{edge} and numerical checks are not needed for
either theorem.

\section{The normalized reference}

\begin{lemma}\label{ref}
There is a real entire function $g$ with left limit zero, first critical point $v_0=0$, subsequent critical points $v_j$ and $g(v_j)=(-1)^j$. Its dilation can be chosen so that
\[
 v_j=Y_j-h_*+b_*/Y_j+O(Y_j^{-2}).
\]
It has order $3/2$. Near the large positive ray $g=\cos\phi$ with $\phi(v_j)=\pi j$ and a differentiable sectorial expansion
\begin{equation}\label{phase}
 \phi(z)=\pi z^{3/2}+p_1 z^{1/2}+p_2 z^{-1/2}+O(z^{-3/2}).
\end{equation}
On the negative ray $\log g(-t)=-\pi t^{3/2}+O(t^{1/2})$, also differentiably.
\end{lemma}
\begin{proof}
By \cite[Theorem 2 and the following existence statement]{EY} choose a Laguerre--P\'olya function with this critical sequence and left limit, unique in that class up to an increasing affine change. Translate the first critical point to zero. There is one simple zero $u_j$ in each $(v_{j-1},v_j)$ and no others. All critical points are simple by the strict decrease of the logarithmic derivative between zeros. Normalization gives
\[
 g(z)=e^{-az^2}\prod_{j\ge1}E(z/u_j),\qquad a\ge0,\qquad \sum u_j^{-2}<\infty .
\]
For $f=g^2$, the lines through the critical points have $|f(v_j+iy)|>1$ for $y\ne0$. On bounded real intervals $|f(x+iy)|$ grows faster than every power of $|y|$, uniformly as $|y|\to\infty$. Compare each factor at height one and retain arbitrarily many factors for growth. In a strip between consecutive lines the equation $f=\sigma$ for $0<\sigma<1$ has two roots by comparison with $f=0$ on a tall rectangle. Both lie on the real axis. Passing to the limit at $\sigma=1$ excludes nonreal solutions there as well. Thus $f$ avoids $[0,1]$ off the real axis in the right half-plane.

On $\Re t>0$ put $V_0(t)=2\log g(-t^2)+\log4$ with the branch real for positive $t$. In $\pi/4<|\arg t|<\pi/2$ put
\[
 V_1=V_0-2\log\frac{2}{1+\sqrt{1-1/f(-t^2)}} .
\]
Take the square root with positive real part and the logarithm that tends to zero for large $|f|$. Then $\cosh V_1=2f(-t^2)-1$. Indeed the exponential of $V_1$ is $2f-1+2f\sqrt{1-1/f}$, with $f$ evaluated at $-t^2$. On approach to the imaginary axis the boundary values of $f$ lie in $[0,1]$, so the continuous boundary values of $V_1$ are purely imaginary. Away from the origin this continuation can be seen locally from
$e^{V_1}=2f-1+2\sqrt{f(f-1)}$ with the matching sign. At $f=0,1$
the contact is quadratic, so the local square root is analytic and
the exponential is nonzero. Its local logarithm can be matched to
$V_1$ on the sector side. Elsewhere use reflection. Approaching
$t=-i\sqrt{v_j}$ from the right sends $-t^2$ to $v_j$ from above.
Each of the $j$ preceding factors $1-z/u_k$ then has limiting
argument $-\pi$ on the branch continued from the negative real axis,
and the remaining factors have argument zero in the limit. The
correction to $V_0$ tends to $-2\log2$, giving $V_1(-i\sqrt{v_j})=-2\pi i j$.

Use $V_0$ for $|\arg t|<\pi/4$ and $V_1$ in the two remaining sectors. Reflect by $V(t)=-\overline{V(-\bar t)}$ to the left. The jumps on the four diagonal rays decay faster than any power by the vertical growth just proved. In every sector $V=O(1+|t|^4)$. For the central sector bound each logarithmic factor by $C|t|^4/u_j^2$ using $\Re(-t^2)\le0$. In the outer sectors $\Re V_1\ge0$ by continuation from the diagonal at infinity and avoidance of $[0,1]$. The hyperbolic cosine identity bounds it by $C+\log^+|f|$. For the imaginary part use bounded arguments plus the linear terms when $|t|^2/u_j\ge1/2$ and the quadratic bound otherwise. The Gaussian term has the same fourth-order bound.

Apply Cauchy's formula to $V(t)/t^5$ on the four sectors of an annulus and send the outer radius to infinity. The inner circle and jumps have finite absolute moments of every order. Expanding the Cauchy kernel gives a common Laurent asymptotic expansion away from the rays, since there $|t-w|\gtrsim |t|+|w|$ for $w$ on a jump ray. Explicitly, let $\dd\mu(w)$ collect the oriented inner arcs and the
two opposite traces on each ray, weighted by $V(w)/(2\pi i w^5)$,
combining the traces before integration. For any integer $r\ge0$,
\[
 V(t)=-\sum_{k=0}^r t^{4-k}\int w^k\,\dd\mu(w)+O(|t|^{3-r}).
\]
The remainder follows by integrating the geometric remainder
$w^{r+1}/(t^{r+1}(w-t))$ and multiplying by $t^5$.
Conjugation and reflection imply oddness. Hence
\[
 V(t)=a_3t^3+a_1t+a_{-1}/t+O(t^{-3}).
\]
On the positive ray $V_0(t)\le\log4+2\log(1+t^2/u_1)-2t^2/u_1$, forcing $a_3<0$ and the product forces $a=0$. Dilate so that $a_3=-2\pi$. On the positive $z$ ray take $\phi(z)=iV_1(-i\sqrt z)/2$ with its continuation. The sign of the cosine is fixed by the critical values. In particular the argument for the two axes uses one common expansion, since the inner-circle and jump integrals have the same moments regardless of the sector containing the evaluation point. Cauchy estimates on smaller sectors justify differentiation. Inversion gives $h_*=2p_1/(3\pi)$ and $b_*=h_*^2/4-2p_2/(3\pi)$. Finally $u_j\asymp j^{2/3}$ by interlacing, giving order $3/2$ by the canonical product bounds, splitting at $u_j=2|z|$.
For clarity, the same moments also give the next term. Write $p_3$
for the coefficient of $z^{-3/2}$ in $\phi$. Extending the expansion
of $V$ through $a_{-3}t^{-3}$ with remainder $O(t^{-5})$ gives
$p_1=a_1/2$, $p_2=-a_{-1}/2$, $p_3=a_{-3}/2$ and
\[
 \log g(-x)=-\pi x^{3/2}+p_1\sqrt x-\log2
 -p_2 x^{-1/2}+p_3 x^{-3/2}+O(x^{-5/2}).
\]
In particular, writing $Y=Y_j$, one has
\[
 v_j=Y-h_*+b_*/Y+
 \left(\frac{h_*b_*}{2}-\frac{h_*^3}{24}
       -\frac{2p_3}{3\pi}\right)Y^{-2}+O(Y^{-3}).
\]
Indeed put $u=1/Y$ and $s=1-h_*u+b_*u^2+Du^3$.
In $\phi(Ys)/(\pi Y^{3/2})$ the coefficients of $u,u^2$ vanish
by the preceding choices. The cubic coefficient is
$3D/2-3h_*b_*/4+h_*^3/16+p_3/\pi$. Setting it to zero leaves
an error $O(u^4)$ in the normalized phase, whose derivative with
respect to $s$ tends to $3/2$ near $s=1$. This calculation concerns
the reference only and imposes no extra remainder condition on candidates.
\end{proof}

Hadamard factorization of $g'$ now yields the reference $P$ up to a negative constant. Write $v_j=W(j)$ for the smooth inverse of $\phi/\pi$ at large indices. With $X_j=(1+j)^{2/3}$,
\begin{align}
 W'(t)&\asymp t^{-1/3},\quad W^{(k)}(t)=O(t^{2/3-k})\quad (k=2,3),\nonumber\\
 1/g''(v_j)&=(-1)^{j+1}a(j),\quad a^{(k)}(t)=O(t^{-2/3-k})\quad (0\le k\le2),\label{smooth}\\
 |g''(v_j)|&\asymp X_j,\qquad g'''(v_j)/g''(v_j)=O(X_j^{-1}).\nonumber
\end{align}
Indeed $a(t)=\phi'(W(t))^{-2}$. In disjoint disks $|t|\le2\kappa X_j^{-1/2}$ with $\kappa>0$ small,
\begin{equation}\label{disk}
 g'(v_j+t)=g''(v_j)t Q_j(t),\quad Q_j(0)=1,\quad |Q_j|+|1/Q_j|\lesssim1.
\end{equation}
This follows from the sine of the phase increment in \eqref{phase}. Finitely many disks can be accommodated by reducing $\kappa$.

\section{Rigidity and compactness}

\begin{lemma}\label{rigid}
Two candidates with the same $z_-$ and the same $z_i$ for all $i\ge1$
coincide. In particular, zero data determine the reference.
\end{lemma}
\begin{proof}
For each candidate put $F(z)=1-(2/A_0)\int_0^z P(u)\,\dd u$.
The derivative $F'$ belongs to the Laguerre--P\'olya class by its
real genus-one product, since $\sum_{j\ge1}w_j^{-2}<\infty$.
Thus $F$ is a primitive in the MacLane--Vinberg class
\cite[pp.~1--2]{E}. This applies to the derivative without any
hypothesis about the zeros of $F$ itself.
Its complete ordered list of critical points is $(w_i)_{i\ge0}$,
all simple. Its augmented critical sequence is given by
\[
 F(-\infty)=1-e^{z_-},\qquad F(w_0)=1,\qquad
 F(w_{i+1})-F(w_i)=2(-1)^{i+1}e^{z_i}\quad(i\ge0).
\]
Indeed $P<0$ on the negative ray and has sign $(-1)^i$ on the
$i$th positive interval. The right end has infinitely many critical
points and requires no appended value.

By uniqueness for this augmented sequence
\cite[pp.~1--2]{E} (see also \cite[Sec.~3]{EY}), two such primitives
satisfy $F_1(z)=F_2(az+d)$ with real $a\ne0,d$. The critical sets are
bounded only on the left, so $a>0$. Their least points are both zero,
so $d=0$. Now $aw_i^{(1)}=w_i^{(2)}$ and $w_i^{(l)}/Y_i\to1$ for
$l=1,2$, giving $a=1$. Since $P'(0)=1$, the common $F''(0)=-2/A_0$
recovers $A_0$, hence $P$ and its exponential parameter $c$.
The positions determine $h,b$ by \eqref{tail}.
\end{proof}
This is a qualitative application of the classification theorem.
The quantitative bounds in Theorem~\ref{main} remain centered at zero.

\begin{lemma}\label{compact}
Along any sequence with $m\to\infty$ and $R_m\to0$, the parameters $h,b,c$ and every fixed $w_i$ converge to their reference values.
\end{lemma}
\begin{proof}
Each fixed $|z_i|\le\sqrt i R_m$ eventually. The two node bounds and \eqref{tail} bound $h,b$ by subtraction. Uniformly at large indices $w_j\asymp Y_j$ and $w_{j+1}-w_j\asymp j^{-1/3}$. Extract coordinatewise limits including $h,b$. Initially collisions are allowed. Multiply $P$ by $\prod_{j=1}^k w_j$ for a fixed large $k$, writing the result as
\[
 e^{\gamma z} z\prod_{j=1}^k(w_j-z)\prod_{j>k}E(z/w_j),\qquad
 \gamma=c+\sum_{j=1}^k1/w_j .
\]
The factor after removal of $e^{\gamma z}$ converges locally uniformly to a function that is not identically zero by uniform summability of the reciprocal squares in the tail. Intervals $k+1$ and $k+3$ remain separated with positive limiting lengths. Their area ratio tends to one, excluding escape of $\gamma$ in either direction by exponential comparison. Extract a limit of $\gamma$. Every fixed rescaled area then has the same positive limit, excluding all collisions, including at zero. Thus $c$ converges along this subsequence. The negative-axis estimate is now uniform, so the left integral converges too. Lemma~\ref{rigid} identifies the limit. The common remainder in \eqref{tail} identifies $h,b$ there. This proves convergence of the full sequence.
\end{proof}

\section{An inverse estimate on dyadic blocks}

For $N=1,2,4,\ldots$ write $\sI_N=[N,2N)\cap\mathbb Z$ and $\bn{u}=(N^{-1}\sum_{i\in\sI_N}|u_i|^2)^{1/2}$. Throughout the upper bound let $R_m+m^{-1}$ be sufficiently small. Align the two sequences by putting
\[
 s_0=h-h_*,\quad t_i=w_i+s_0=v_i+d_i,\quad B=b-b_*,
 \qquad M=|d_0|+\sup_N N^{1/3}\bn{d}.
\]
Here $d_0=s_0$ and $d_i=B/Y_i+O(Y_i^{-2})$ for large $i$. By Lemma~\ref{compact} and the uniform bound $|d_i|\lesssim X_i^{-1}$, both $M$ and $\tau=\sup_i(1+i)^{1/2}|d_i|$ tend to zero. Comparing on a block and taking $N\asymp M^{-1}$ gives
\begin{equation}\label{B}
 |B|\lesssim MN^{1/3}+N^{-2/3},\qquad |B|\lesssim M^{2/3}
\end{equation}
with the zero case immediate.

Remove the exponential factor by defining
\begin{equation}\label{ratio}
 p(z)=g'(z)\prod_{j\ge0}\left(1-\frac{d_j}{z-v_j}\right),\qquad
 -2P(z-s_0)/A_0=\lambda e^{\beta z}p(z).
\end{equation}
All apparent poles cancel. Pairing the genus-one factors gives the second identity with real $\beta$ and $\lambda>0$ by the sign to the left. Indeed $\sum_{j\ge1}|d_j|/v_j<\infty$ and the differences of reciprocal points in the tail are summable. Define
\[
 G(z)=\int_{-\infty}^z p,\quad U_- =G(t_0),\quad U_i=\tfrac12\int_{t_i}^{t_{i+1}}|p|,
 \qquad D=|U_--1|+|U_0-1|+\sup_N\bn{U-1}.
\]
The integral starts on the real axis. The normalization in \eqref{ratio} fixes the scale of $p$ at infinity. The defining equation for $p$ does not involve $c$, and neither $U_0$ nor $U_-$ is set to one by hand. On $x\le-1$ the ratio $p/g'$ is uniformly bounded by the product. Also $p\to g'$ locally uniformly.

For large positive $x$ omit a closest $v_k$. Then
\begin{equation}\label{rough}
 \sum_{j\ne k}\frac{|d_j|}{|x-v_j|}\lesssim x^{-1/2}\log(2+x).
\end{equation}
Outside $[x/2,2x]$ sum the two power tails separately. Inside use spacing comparable to $x^{-1/2}$. Since $|g'(x)|\lesssim\sqrt x$ and $|g'(x)/(x-v_k)|\lesssim x$, this gives $|p-g'|\lesssim\log(2+x)$ there. Integrating over intervals of length $O(x^{-1/2})$ and moving the endpoints gives $U_i\to1$ uniformly at large indices. More explicitly, on the $i$th reference interval the integral of $|p-g'|$ is $O(X_i^{-1/2}\log(2+X_i))$. Moving a reference endpoint costs $O(X_i d_i^2)$ for the integral of $|g'|$, by \eqref{disk}. These bounds first control all indices above a fixed cutoff. Below it, local convergence and dominated convergence on the negative ray apply. Thus $D\to0$. The omitted factor also gives, uniformly including the finite part by local convergence of the paired factors,
\begin{equation}\label{point}
 |p(v_i)/g''(v_i)|\asymp |d_i|,\qquad |G(v_i)-G(t_i)|\lesssim X_i d_i^2 .
\end{equation}

\begin{proposition}\label{inverse}
The aligned displacement satisfies $M\lesssim D$.
\end{proposition}
\begin{proof}
Set $e_j=G(t_j)-(-1)^j$, $H=(G-g)/g'$ and $\gamma_j=\Res_{z=v_j}H$. With $\Delta e_j=e_{j+1}-e_j$ we have
\begin{align}
 |e_0|&\le D,\quad |\Delta e_j|=2|U_j-1|,\quad |e_j|\lesssim D(1+j),\nonumber\\
 \gamma_j&=(-1)^{j+1}a(j)e_j+q_j,\qquad |q_j|\lesssim d_j^2 .\label{res}
\end{align}
Here $a(j)=1/|g''(v_j)|$ also at small indices. In particular $\sum_{\sI_N}|\Delta e_j|\le2DN$.

\paragraph{Partial fractions.}
We claim in index order that
\begin{equation}\label{pf}
 H(z)=\sum_{j\ge0}\gamma_j/(z-v_j).
\end{equation}
Let $R=(v_n+v_{n+1})/2$ and $\Gamma_R=\partial[-R,R]^2$ in the
complex plane, positively oriented. In fact we prove
\begin{equation}\label{cutpf}
 \sup_{|z|\le R/2}\left|H(z)-\sum_{j=0}^n\frac{\gamma_j}{z-v_j}\right|
 \lesssim \frac{\log R}{R},
\end{equation}
with the difference continued through the poles. The constants are
uniform in the small-data regime. We estimate the integral of $|H|$
on the boundary, allowing a large value at the right real crossing.

Write $A=G-g$, $B_0=p/g'-1$. On either vertical side and throughout
$|x|\le R$, $R/2\le |y|\le R$, we have
\[
 |B_0(x+iy)|\lesssim R^{-1/2}\log R.
\]
Indeed bound the product difference by $\exp(\sum |d_j|/|z-v_j|)-1$.
On the right use \eqref{rough} at $R$ and restore the closest term
using the midpoint spacing. Elsewhere in these regions, except on the
right side already treated, the denominators are comparable to $R+v_j$.
Splitting at $v_j=R$ then gives $O(R^{-1/2})$ for the sum.

For $y>0$ the real product gives
\[
 \partial_y\log|g'(x+iy)|=\sum_{j\ge0}\frac{y}{(x-v_j)^2+y^2}.
\]
On $x=R$ this is at least $c_0\sqrt R$ for
$C_0/\sqrt R\le y\le R$ with $C_0$ large. Indeed $[R,R+y]$
contains at least a constant times $y\sqrt R$ nodes by \eqref{smooth}.
Thus, for $0\le u\le y\le R$,
\[
 \frac{|g'(R+iu)|}{|g'(R+iy)|}\lesssim
 \exp[-c_0\sqrt R(y-u)] .
\]
The implicit factor covers the first $C_0/\sqrt R$ of height by
monotonicity. By the real bound on $p-g'$ after \eqref{rough},
$|A(R)|\lesssim R\log R$, while $|g'(R)|\asymp\sqrt R$
since the phase at the midpoint is $(n+1/2)\pi+O(R^{-3/2})$.
Integrating $A'=B_0g'$ vertically gives
\[
 |H(R+iy)|\lesssim \sqrt R\log R\,e^{-c_0\sqrt R y}
                  +R^{-1}\log R .
\]
Its integral over this half-side is $O(\log R)$.

On the left, the negative-ray expansion of Lemma~\ref{ref} gives
$g(-R)/|g'(-R)|\lesssim R^{-1/2}$. The preceding product estimate
on the negative ray gives $|B_0(-t)|\lesssim t^{-1/2}$ for $t\ge R$.
Integration from $-\infty$ therefore gives $|H(-R)|\lesssim R^{-1}$.
For $|x|\le R$ and $0<y\le R$ retain $2R\le v_j\le3R$ in the
logarithmic derivative to obtain a lower bound $c_1y/\sqrt R$.
The resulting vertical integral on the left is controlled by
\[
 |H(-R+iy)|\lesssim R^{-1}+R^{-1/2}
 \int_0^y e^{-c_1(y^2-u^2)/(2\sqrt R)}\,\dd u
 \lesssim R^{-1}+R^{-1/2}\min(y,\sqrt R/y).
\]
Integration, split at $R^{1/4}$, costs $O(\log R)$.

On the top start at height $R/2$. There $H$ is at most polynomial
in $R$, uniformly in $x$. Indeed the real-axis term $A(x)$ divided
by $|g'(x+iR/2)|$ is bounded for $x\le-1$ by the negative-ray
estimate and monotonicity. For $x\ge-1$ use $A(x)=O(R\log R)$ and
$|g'(x+i)|\gtrsim1$ by \eqref{phase} and absence of nonreal zeros
of $g'$. The vertical integrals up to $R/2$ cost $O(R)$ after
division, since both $|p|$ and $|g'|$ increase with height by
their real products and $|p/g'|$ is bounded at $R/2$.
On the last half the logarithmic derivative is bounded below by a
constant times $\sqrt R$. The starting term is exponentially damped
and integrating $A'=B_0g'$ gives $|H(x+iR)|\lesssim R^{-1}$.
Conjugation supplies the remaining sides.

Consequently $\int_{\Gamma_R}|H(w)|\,|\dd w|\lesssim\log R$.
For $|z|\le R/2$ off the poles, the residue theorem gives
\[
 H(z)-\sum_{j=0}^n\frac{\gamma_j}{z-v_j}
 =\frac{1}{2\pi i}\int_{\Gamma_R}\frac{H(w)}{w-z}\,\dd w .
\]
This proves \eqref{cutpf} and then \eqref{pf} in index order,
without an undetermined constant. The same bound applies to the
error in each regular part at $v_i\le R/2$.

\paragraph{Cancellation.}
Since $g'(v_i)=0$ and $g''(v_i)\ne0$, the constant term of the quotient at $v_i$ is $p(v_i)/g''(v_i)-\gamma_i g'''(v_i)/(2g''(v_i))$. Matching it to the regular part of \eqref{pf} gives
\begin{equation}\label{atpole}
 \frac{p(v_i)}{g''(v_i)}
 =\sum_{j\ne i}\frac{\gamma_j}{v_i-v_j}+\gamma_i\frac{g'''(v_i)}{2g''(v_i)}.
\end{equation}
For $i\in\sI_N$ the linear contribution from $j<N/2$ or $j\ge4N$ is $O(DN^{-1/3})$ pointwise, as follows. On a distant dyadic block of length $l$ the maximum
and total variation of $a(j)/(v_i-v_j)$ are each
$O(l^{-2/3}/(N^{2/3}+l^{2/3}))$ by \eqref{smooth}.
Pairing adjacent alternating terms using \eqref{res} bounds the block
by $O(Dl^{1/3}/(N^{2/3}+l^{2/3}))$. Sum geometrically on either
side of $N$. Index zero is harmless. Take a smooth cutoff $\chi(j/N)$ supported in $(1/2,4)$ and equal to one on $[3/4,5/2]$. The transition outside the cutoff is separated from $i$ and admits the same pairing. On the support,
\[
 \frac{a(j)}{v_i-v_j}=\frac{a(i)}{W'(i)(i-j)}+L_{ij},
 \quad |L_{ij}|\lesssim N^{-4/3},\quad |\partial_j L_{ij}|\lesssim N^{-7/3}.
\]
Indeed take the divided difference of $a(j)/\int_0^1 W'(i+t(j-i))\,\dd t$, whose derivatives of orders $k=0,1,2$ are $O(N^{-1/3-k})$. Pair the remainder including the continuous diagonal and then subtract that term. Its contribution is $O(DN^{-1/3})$.

For the singular term put $u_j=\chi(j/N)e_j$ and extend by zero. The convolution kernel $(-1)^k/k$ for $k\ne0$, zero at zero, has multiplier $i\theta$ on $(-\pi,\pi)$ by Abel summation of the logarithmic series. Since $|\theta|\le(\pi/2)|1-e^{-i\theta}|$, Parseval bounds the output norm by $(\pi/2)\|\Delta u\|_2\lesssim D\sqrt N$. The cutoff difference costs $O(1/N)$ times $\sup|e_j|$ per entry. Multiplication by $a(i)/W'(i)=O(N^{-1/3})$ gives the required block RMS of $O(DN^{-1/3})$. The linear diagonal in \eqref{atpole} obeys the same estimate by \eqref{smooth}. The cancellation here uses a difference of the input. The unmodulated kernel in the forward bound below is only applied directly to the input.

\paragraph{Absorption.}
The near kernel has absolute row and column sums $O(N^{1/3}\log(2N))$. There $\|q\|_2\lesssim\tau N^{-1/2}MN^{1/6}$. The resulting block RMS is $O(\tau MN^{-1/3})$ since $N^{-1/6}\log(2N)$ is bounded. In a distant block $\sI_l$ we have $\sum |q_j|\lesssim\tau M l^{1/6}$. Dividing by $N^{2/3}+l^{2/3}$ and summing over dyadic $l$ gives $O(\tau MN^{-1/2})$. The column $j=0$ contributes $O(\tau M N^{-2/3})$ for large $N$. The quadratic diagonal is smaller by \eqref{smooth}. At index zero the distant sums converge by the same bounds, and finitely many small indices contribute $O(D+\tau M)$ using \eqref{res}. Together with \eqref{point} this proves $M\lesssim D+\tau M$. Lemma~\ref{compact} permits absorption.
\end{proof}

\section{Unobserved blocks and finite data}

\begin{lemma}\label{forward}
For all large dyadic $N$,
\[
 \bn{U-1}\lesssim T_N:= M^{1/3}N^{-2/3}+M^{2/3}N^{-1/3}+N^{-1}.
\]
\end{lemma}
\begin{proof}
The case $M=0$ gives $p=g'$ and $U_i=1$ directly. Assume $0<M<1$. On the real cell closest to $v_k$, $k\in\sI_N$, put $\ell=N^{-1/3}$. Remove the closest factor and consider
\[
 L_k(x)=\sum_{j\ne k}\log(1-d_j/(x-v_j)).
\]
The logarithms are real and the sum is uniformly small by \eqref{rough}. We bound the block RMS of the cell suprema of $|L_k|$.

For $j<N/2$ the denominator is bounded below by a constant times $N^{2/3}$. Up to index $M^{-1}$ use $\sum_{\sI_l}|d_j|\le M l^{2/3}$ and sum dyadically. Thereafter use $|d_j|\lesssim |B|j^{-2/3}+j^{-4/3}$. Thus
$\sum_{j<N/2}|d_j|\lesssim M^{1/3}+|B|N^{1/3}$, including index zero. The part $j\ge4N$ costs $O(|B|N^{-1/3}+N^{-1})$. Both estimates suffice by \eqref{B}.

In the remaining range $|d_j|\lesssim A:=|B|N^{-2/3}+N^{-4/3}$. Linearizing the logarithm costs $O((A/\ell)^2)$, and replacing $x$ by $v_k$ in the linear term costs $O(A/\ell)$, both by summability of inverse squares of index distances. Now
\[
 (v_k-v_j)^{-1}=(W'(k)(k-j))^{-1}+O(N^{-2/3}).
\]
The remainder costs $O(A/\ell)$. The kernel $1/n$ off zero has multiplier $-i(\pi-\theta)$ for $0<\theta<2\pi$, of modulus at most $\pi$. Apply it to the near part of $d$ extended by zero, with norm $O(\sqrt N A)$. The main term is independent of $x$ and has block RMS $O(A/\ell)$. This gives the asserted cell estimate without a logarithmic loss.

On a cell, $|g'|\lesssim1/\ell$ and $|g'(x)/(x-v_k)|\lesssim1/\ell^2$. Restoring the omitted factor bounds the cell integral of $|p-g'|$ by $C(\sup |L_k|+|d_k|/\ell)$. Moving the endpoints in the integral of $|g'|$ costs $O((A/\ell)^2)$ by \eqref{disk}. Each interval meets a bounded number of cells with bounded overlap. Adjacent dyadic blocks at the two ends satisfy comparable estimates.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{main}]
Use $R_m$ since $R_m\le\rho_m$. Define $T_m$ by the same expression as in Lemma~\ref{forward}. In each of $[m/4,m/3]$ and $[3m/4,m]$ the average of $z_i^2$ is $O(R_m^2)$ and that of $(U_i-1)^2$ is $O(T_m^2)$ by covering with boundedly many dyadic blocks. Choose one index in each range where the sum of the two squares is at most a constant times $R_m^2+T_m^2$. By \eqref{ratio} and the integral mean value theorem
\[
 z_i=\log\lambda+\beta\xi_i+\log U_i,\qquad t_i\le\xi_i\le t_{i+1}.
\]
The two selected points are separated by at least a constant times $m^{2/3}$. Subtraction and substitution give
\[
 |\log\lambda|+m^{2/3}|\beta|\lesssim R_m+T_m .
\]
Here $\beta$ need not vanish. From the uniform convergence of the normalized areas established before Proposition~\ref{inverse}, $1/2<U_i<2$ for every $i$. Hence, for $N\le m$,
\[
 N^{-1}\sum_{i=N}^{\min(2N-1,m)} |U_i-1|^2
 \lesssim N^{-1}\sum_{i=N}^{\min(2N-1,m)}z_i^2+(R_m+T_m)^2
 \lesssim (R_m+T_m)^2.
\]
This uses the initial segment ending at the upper summation limit. Index zero uses $z_0=0$. On the left use $e^{z_-}=\lambda\int_{-\infty}^{t_0} e^{\beta x}|p(x)|\,\dd x$ and the uniform negative-ray decay to obtain $|U_--1|\lesssim R_m+T_m$. For an incomplete block the squared sum over its unobserved part, divided by $N$, is bounded by the corresponding full-block mean. Unobserved portions have $N>m/2$, so Lemma~\ref{forward} applies there with $T_N\lesssim T_m$. Consequently
\[
 M\lesssim D\lesssim R_m+M^{1/3}m^{-2/3}+M^{2/3}m^{-1/3}+m^{-1}.
\]
Young's inequality bounds each mixed term by $\eps M+C_\eps/m$ for arbitrary $\eps>0$. Absorb and use $d_0=h-h_*$ and \eqref{B}.
\end{proof}

\section{Preserving an initial block of critical values}

\begin{proposition}\label{deform}
For each sufficiently small fixed $\eps\ne0$ of either sign and all large integers $n$, a candidate in the class with slack satisfies
\[
 \rho_n=0,\quad \sup_m\rho_m\lesssim |\eps|/n,\qquad
 b-b_*=-\eps n^{-2/3}+O(\eps^2 n^{-5/3}).
\]
\end{proposition}
\begin{proof}
Write $L=n^{2/3}$ and $\delta=|\eps|$. Perturb the primitive by
\[
 f=g+g'H,\qquad H(z)=\sum_{j=0}^{3n}\frac{r_j}{z-v_j}.
\]
In this section $H$ denotes the rational perturbation factor. The apparent poles of $f$ cancel. Put $\psi(u)=(u-2)(3-u)$ on $[2,3]$, extended by zero, and set
\[
 r_j=\frac{\eps}{L}\frac{\psi(j/n)}{\sum_{k=2n}^{3n}\psi(k/n)}
 \quad(2n\le j\le3n).
\]
These residues sum to $\eps/L$ and have size $O(\delta L^{-5/2})$. Leave the real coordinates $0\le j\le n+1$ free in the box $|r_j|\le A\delta^2 L^{-4}$ for a fixed large $A$. All remaining residues are zero.

\paragraph{Locating every critical point.}
Write $H_i(t)=\sum_{j\ne i}r_j/(v_i+t-v_j)$ and $D_i=Q_i'/Q_i$. By \eqref{disk}, $D_i=O(\sqrt{X_i})$ and $D_i'=O(X_i)$ on the disks of half the stated radius. For a sufficiently large fixed $C_0$, on these disks with $i\le C_0 n$ we have
\begin{equation}\label{local}
 |H_i(t)|\lesssim\delta L^{-2},\qquad |H_i'(t)|\lesssim\delta L^{-3/2}.
\end{equation}
Indeed the free coordinates contribute at most $O(A\delta^2 L^{-7/2}\log n)$ and $O(A\delta^2 L^{-3})$ by spacing. The prescribed band satisfies the derivative bound by inverse-square summation. If the index distance to the band is at least $n/2$, use denominators of size at least a constant times $L$. Otherwise return to $t=0$ by the derivative bound and replace $1/(v_i-v_j)$ by $1/(W'(i)(i-j))$ with error $O(L^{-1})$. In a symmetric index range about $i$ containing the support, subtract $\psi(i/n)$ in the numerator. Lipschitz continuity bounds each resulting summand in the sum with denominator $i-j$ by $C/n$. This proves \eqref{local} with constants independent of $A$ once $n$ is sufficiently large depending on $A$.

The regularized equation is
\begin{equation}\label{critical}
 \frac{f'(v_i+t)}{g''(v_i)Q_i(t)}
 =t+H_i(t)+tH_i'(t)+D_i(t)(r_i+tH_i(t)).
\end{equation}
For $i< n$ the band is separated by order $L$, so its derivative contribution is actually $O(\delta L^{-3})$. Together with the free-coordinate estimate this gives $|tH_i^{\prime}(t)|\lesssim\delta L^{-2}$ even on the larger disks at small indices. For $n\le i\le C_0n$ use $|t|\lesssim L^{-1/2}$. On $|t|=\kappa X_i^{-1/2}$ the terms after $t$ are $O(\delta L^{-2})$. Rouch\'e's theorem gives one simple zero $\Delta_i$, real by symmetry, with $|\Delta_i|\lesssim\delta L^{-2}$.

For $i>C_0 n$ choose $C_0$ so all poles lie below $v_i/2$. Put $S=\sum r_j$. Since $\sum |r_j|\lesssim\delta/L$ and $\sum |r_j|v_j\lesssim\delta$,
\[
 H_i(t)=S/v_i+O(\delta/v_i^2),\qquad H_i'(t)=O(\delta/(Lv_i^2)).
\]
The same argument gives one root with $|\Delta_i|\lesssim\delta/(Lv_i)$. Now $D_i(0)=g'''(v_i)/(2g''(v_i))=O(v_i^{-1})$, so $D_i(\Delta_i)=O(v_i^{-1}+\delta/L)$. Returning to \eqref{critical} gives
\begin{equation}\label{shift}
 \Delta_i=-S/v_i+O(\delta/v_i^2).
\end{equation}

To exclude other roots fix $n$ and take $|z|=R=(v_k+v_{k+1})/2$ with $k\to\infty$. The canonical product gives $|g''/g'|\lesssim\sqrt R\log R$ there. For $v_j<R/2$ sum the reciprocal terms, for $v_j>2R$ sum $O(R/v_j^2)$, and in between use $|z-v_j|\ge|R-v_j|$ and spacing. Then $f'/g'=1+(g''/g')H+H'=1+o(1)$. The local disks already account for the full count inside each such circle.

\paragraph{Correcting the observed heights.}
For $0\le i\le n+1$ define
\[
 E_i(r)=\frac{f(v_i+\Delta_i)-g(v_i)}{g''(v_i)}
 =\int_0^{\Delta_i} t Q_i(t)\,\dd t+
 Q_i(\Delta_i)(r_i+\Delta_i H_i(\Delta_i)).
\]
By \eqref{local}, $|E_i-r_i|\le C\delta^2 L^{-4}$ with $C$ independent of $A$ for large $n$, since $|Q_i(\Delta_i)-1|\lesssim\delta L^{-3/2}$. Take $A>2C$. The map $r\mapsto r-E(r)$ on the free coordinates preserves the box. Simplicity permits implicit differentiation and the derivative through the location vanishes by stationarity. Thus
\[
 \partial_{r_j}E_i=Q_i(\Delta_i)
 \begin{cases}
 1 & i=j,\\
 \Delta_i/(v_i+\Delta_i-v_j)&i\ne j .
 \end{cases}
\]
For the diagonal, $|Q_i(\Delta_i)-1|\lesssim\delta L^{-3/2}$. For off-diagonal indices in the box, $|v_i+\Delta_i-v_j|\gtrsim L^{-1/2}|i-j|$. The maximum absolute row sum of the difference from the identity is $O(\delta L^{-3/2}\log n)$. Contraction gives a fixed point with all the observed heights unchanged.

\paragraph{Returning to the candidate class.}
Translate to $\widehat f(z)=f(z+\Delta_0)$ and put $w_i=v_i+\Delta_i-\Delta_0$. The left limit is zero by the negative-ray expansion. The derivative has order at most $3/2$ and all its zeros have been counted. Hadamard factorization gives $\widehat f'=-C P$ with $C>0$. The height differences give $CA_-=1$ and $CA_i=2$ for $0\le i\le n$. Therefore $\rho_n=0$.

By \eqref{shift}, $h=h_*+\Delta_0$ and $b=b_*-S$. For $1\le i\le C_0 n$, $Y_i^2|\Delta_i+S/Y_i|\lesssim\delta$ by $Y_i\lesssim L$. For larger $i$ use \eqref{shift} and $1/v_i-1/Y_i=O(Y_i^{-2})$. Thus the weighted remainder increases by at most $C\delta$ and the fixed nodes converge. Slack suffices for membership. Finally $S=\eps/L+O(n\delta^2 L^{-4})$.

For $i\le C_0n$ the formula for $E_i$ also applies to the uncorrected heights. Multiplication by $|g''(v_i)|\lesssim L$ gives a change $O(\delta L^{-3/2})$. Beyond this range $r_i=0$ and the change is $O(\delta^2/(L^2v_i))$. To see the effect on the observations, write $\alpha_i=f(v_i+\Delta_i)-(-1)^i$. Then
\[
 \frac{A_i}{A_0}=1+\frac{(-1)^i}{2}(\alpha_i-\alpha_{i+1}).
\]
The normalizing gap is exactly two. For large $n$ the absolute change of each ratio is below $1/2$, and the logarithmic errors are uniformly $O(\delta/n)$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
Choose $n=m$ to obtain the truncation lower bound. For $\eta>0$ take $n=\lceil C_3/\eta\rceil$ with $C_3$ large to obtain the noise lower bound simultaneously for every $m$. Take the larger of the two bounds and use $R_m\le\rho_m$.

Finally hold one sufficiently large $n$ fixed. The left observation is zero and the distant height estimate gives $z_i=O_n(i^{-2/3})$. These errors are square summable, so $G_m=O_n(m^{-1/2})$ while $b-b_*$ is fixed and nonzero. Some gap error must be nonzero by Lemma~\ref{rigid}. Hence $R_m$ stays bounded away from zero for large $m$.
\end{proof}

\section{How many prefix checks are needed?}

For $0=k_0<k_1<\cdots<k_s=m$ let $\mathcal K=\{k_1,\ldots,k_s\}$.
Keep the left observation and replace the maximum in $R_m$ by a maximum
over $k\in\mathcal K$, writing $R_{\mathcal K}$ for this error. Set
\[
 q=\max_{1\le j\le s}\frac{k_j}{k_{j-1}+1},\qquad
 \mathcal L_m(\mathcal K)=
 \sup_{\theta\in\cA}\frac{|b-b_*|}{(R_{\mathcal K}+m^{-1})^{2/3}} .
\]
This loss measures the worst ratio over tolerances. It does not describe
the loss at each fixed tolerance. Each check still uses all the gaps in
its prefix.

\begin{theorem}\label{schedule}
Under strict slack, uniformly for all sufficiently large $m$ and all
such sets of lengths,
\[
 \mathcal L_m(\mathcal K)\asymp q^{1/3}.
\]
Thus bounded $q$ is necessary and sufficient for a uniform rate with
the exponent and truncation term of Theorem~\ref{main}.
\end{theorem}
\begin{proof}
For $k_{j-1}<k\le k_j$, the squared sum up to $k$ is bounded by that
up to $k_j$. Hence $R_m\le\sqrt q\,R_{\mathcal K}$.
The upper bound of Theorem~\ref{main} extends to larger errors by
increasing the constant, since the two node bounds and \eqref{tail}
bound $b$ uniformly. This gives the upper estimate.

Fix a nonzero admissibly small $\eps$ in Proposition~\ref{deform}.
For every $n\ge n_0$ its candidate has
\[
 z_-=z_1=\cdots=z_n=0,\qquad |b-b_*|\gtrsim n^{-2/3},
 \qquad \sum_{i\ge1}z_i^2\lesssim n^{-1}.
\]
Indeed the first $O(n)$ terms are individually $O(n^{-1})$ in
absolute value. Beyond $C_0n$ the distant height bound and the gap
identity in that proof give $|z_i|\lesssim n^{-4/3}i^{-2/3}$,
whose squared tail sums to $O(n^{-3})$. All constants here are
independent of $n$.

Choose a maximizing pair $a=k_{j-1}$, $d=k_j$ and set
$n=\max(n_0,a+1)$. If $q>2n_0$, then $n<d$. All checks through
$a$ vanish, and every later check has length at least $d$. Hence
$R_{\mathcal K}\lesssim(nd)^{-1/2}$. Also $m^{-1}\le(nd)^{-1/2}$.
This candidate gives loss at least a constant times
$(d/n)^{1/3}\gtrsim q^{1/3}$. For $q\le2n_0$ simply take $n=m$.
\end{proof}

Checking powers of two and the last length gives $q\le2$.
Conversely, $q\le Q$ implies $k_j+1\le(Q+1)(k_{j-1}+1)$, so
$s\ge\log(m+1)/\log(Q+1)$. Thus logarithmically many checks
suffice and are necessary in order for a uniform bound on the loss.
With only the last check the loss is of order $m^{1/3}$.

\paragraph{A fixed number of checks.}
For $1\le s\le m$ the best loss with exactly $s$ predetermined
prefix checks including $m$ satisfies, under the same slack assumption,
\[
 \min_{|\mathcal K|=s,\ m\in\mathcal K}\mathcal L_m(\mathcal K)
 \asymp m^{1/(3s)}
\]
with constants independent of $s$. In fact let $q_{\min}$ be the
smallest possible $q$. The preceding recursion and $q\ge1$ give
$q_{\min}\ge m^{1/s}/2$. Conversely take the distinct lengths
$\lfloor m^{j/s}\rfloor$ for $1\le j\le s$, retaining $m$ exactly.
The first length is at most $m^{1/s}$, and each subsequent new
length is at most $m^{1/s}$ times one plus its predecessor.
Inserting arbitrary missing lengths to reach $s$ cannot increase $q$.
Thus $q_{\min}\le m^{1/s}$ and Theorem~\ref{schedule} applies.

For an exact test of $q_{\min}\le Q$ with $Q\ge1$, start at $a_0=0$
and iterate $a_j=\min(m,\lfloor Q(a_{j-1}+1)\rfloor)$.
Every feasible $j$th length is at most $a_j$ by induction. Conversely
the iteration increases strictly until reaching $m$, after which one
may insert missing lengths as above. Hence the test is $a_s=m$.
This optimizes the spacing parameter exactly and the loss only up to
constant factors. It does not optimize over arbitrary statistics or
adaptive choices of lengths.

\section{Scope and numerical diagnostics}

The constants are non-effective because compactness enters the absorption step. Estimating a particular coefficient with certified digits would require a verified uniform remainder and quantitative thresholds. The estimates use a left asymptotic gap. They do not address data consisting only of positive gaps.

Two computations illustrate the distinction between cancellation and averaging. The first maximizes the finite alternating-kernel output norm divided by the norm of the first difference with zero extension at both ends. At dimension 512 this quotient is about 1.561, below the analytic bound $\pi/2$. Replacing the alternating kernel by the ordinary one gives about 400.29 for the same quotient.

The second computation uses a fitted derivative model. The first 24 positive nodes are free and the remaining nodes use a ten-coefficient expansion $Y_j+\sum_{k=0}^9 \alpha_k^{\rm fit}Y_j^{-k}$. The fit varies these 34 parameters and the exponential slope. It matches the left half-gap and the gaps with indices $1,\ldots,24$ and $\operatorname{round}(24\cdot3^{j/10})$ for $1\le j\le10$ to the reference ratios, using a truncated left integral. We then add computed local height increments to the ideal alternating heights. With $n=16$ and $\eps=0.01$ the modeled coefficient shift is approximately $-0.00157535$. The fitted tail is shared across record lengths. The table displays
$G_m$ and $R_m$ for the modeled observations. The scripts store the
two right-hand RMS statistics and the signed left log ratio separately.
We take the maximum with the absolute left log ratio for each column.
This does not affect the displayed digits.
\begin{center}
\begin{tabular}{rrr}
\toprule
$m$ & Full-record RMS & Maximum prefix RMS\\
\midrule
64&0.0141730&0.0167595\\
256&0.0070865&0.0167595\\
1024&0.0035433&0.0167595\\
\bottomrule
\end{tabular}
\end{center}
As a cross-check, we solved for the shifted nodes again using the logarithmic derivative of the fitted product. We integrated the absolute value of
\[
 g'(x)\left(1+\sum_j \frac{r_j}{x-v_j}
 \left(\frac{g''(x)}{g'(x)}-\frac1{x-v_j}\right)\right)
\]
between successive shifted nodes. Apparent poles are removable in the full expression. We used 4096 and 8192 explicit factors with a power-sum tail and respectively 16 and 22 Gauss--Legendre points per interval. The negative integral starts at $-9$ and uses four times as many points. For eight record lengths from 8 to 1024 the two errors $G_m$ and $R_m$ from the finer quadrature differed from the height-increment calculation by less than $2\cdot10^{-14}$ in absolute value. This comparison shares the fitted sequence and the correction coefficients. It tests the conversion from heights to integrals and cannot certify the baseline or the omitted negative tail.

For a separate test with $n=8$ and $\eps=0.1$, a root search within ten percent of the smaller neighboring spacing missed sign changes in nine of eleven tested intervals. At 49 percent all eleven brackets showed a sign change. These diagnostics use the accompanying scripts \texttt{audit54.py} and \texttt{direct56.py} and illustrate sensitivity to the search width. The root count in the proof uses complex contours.

\paragraph{Reproducibility.}
The companion includes the fitted parameters, their solver, the diagnostic scripts and the reference tables. The command \texttt{python companion/reproduce.py --full} rebuilds the model and runs the comparisons in a temporary directory. Run \texttt{python check\_tables.py} at the companion archive root to verify the displayed values from the reference tables. Neither theorem depends on the computations.

\paragraph{AI assistance.}
OpenAI ChatGPT was used extensively to develop the mathematical arguments, write and revise the manuscript, and generate and run the numerical checks.

\appendix
\section{Regular parts up to the last retained pole}
We use the notation of Section 4, in particular $R=(v_n+v_{n+1})/2$
and the contour representation following \eqref{cutpf}.

The following refinement is independent of the proof of the inverse
estimate. Put $A=G-g$ as above. We first show $|A(R)|\lesssim\log R$.
For $x$ from a sufficiently large fixed $x_0$ to $R$ work on
$z=x+ix^{-1/2}$. Write $\zeta=z-B/z$ and
$d_j=B/v_j+r_j$ for $j\ge1$, so $|r_j|\lesssim v_j^{-2}$
by \eqref{tail}. Both $g(z)$ and $g(\zeta)$ are bounded and
$|g'(\zeta)|\lesssim\sqrt x$ by \eqref{phase}.
Let $c_*$ be the exponential coefficient in the product for $g'$.
By \eqref{ratio},
\[
 \frac{p(z)}{g'(\zeta)}
 =\frac{1-d_0/z}{1-B/z^2}e^{c_*B/z}
 \prod_{j\ge1}(1-u_j^*)e^{B/(zv_j)},\quad
 u_j^*=\frac{B/(zv_j)+r_j/(z-v_j)}{1-b_j^*},\quad
 b_j^*=\frac{B}{z(z-v_j)} .
\]
Here the exponential in each factor cancels the long-range linear
term. More precisely, with $S(z)=\sum_{j\ge1}r_j/(z-v_j)$,
\[
 \frac{p(z)}{g'(\zeta)}
 =1+\frac{c_*B-d_0}{z}-S(z)+O(x^{-2}\log x),
 \qquad |S(z)|+|S'(z)|\lesssim x^{-1}.
\]
To check this, put $a_j^*=|B/(zv_j)|+|r_j/(z-v_j)|$.
For $x/2\le v_j\le2x$ the sums of $|z-v_j|^{-1}$ and
$|z-v_j|^{-2}$ are $O(\sqrt x\log x)$ and $O(x)$ by spacing and
the chosen height. Here $a_j^*\lesssim x^{-2}(1+|z-v_j|^{-1})$.
Outside this range $|z-v_j|\gtrsim x+v_j$ and
$a_j^*\lesssim 1/(xv_j)$. These estimates give the bounds on $S,S'$
and
\[
 \sum_{j\ge1}\big((a_j^*)^2+a_j^*|b_j^*|\big)
 \lesssim x^{-2}\log x .
\]
For the exterior mixed sum use
$\sum_{j\ge1}1/(v_j(x+v_j))=O(x^{-1/2})$.
Since $\sup_j|b_j^*|\lesssim x^{-1/2}$, expanding the logarithms
near one and then exponentiating proves the formula.

Set $L(z)=(c_*B-d_0)/z-S(z)$. Along the path,
\[
 p(z)\,\dd z=(1+L(z))\,\dd g(\zeta)+O(x^{-3/2}\log x)\,|\dd z|
\]
in the sense of an absolute error bound, since $\zeta'=1+B/z^2$.
Integration by parts costs at most $O(1)+C\int_{x_0}^R x^{-1}\dd x$
by boundedness of $g(\zeta)$ and the bound on $L'$. The starting
value of $G$ is uniformly bounded by local convergence and left decay.
Descending to $R$ costs $O(1)$ since $|p(R+iy)|\lesssim\sqrt R$
for $0\le y\le R^{-1/2}$ by \eqref{phase} and the right-side product
bound. This proves the claim.

Thus on the right side the coefficient of $e^{-c_0\sqrt R|y|}$ in
the bound for $|H|$ can be reduced to $O(R^{-1/2}\log R)$.
For $0\le z\le v_n$ put $s=R-z\gtrsim R^{-1/2}$. In the contour
formula the other three sides contribute $O(R^{-1}\log R)$.
On the right use $1/s$ for the kernel against the exponential and
integrate $(s^2+y^2)^{-1/2}$ against the remaining constant bound.
Consequently, with removable values understood,
\begin{equation}\label{edge}
 \left|H(z)-\sum_{j=0}^n\frac{\gamma_j}{z-v_j}\right|
 \lesssim \frac{\log R}{R}\left(1+\frac1s+\log\frac{2R}{s}\right)
 \lesssim \frac{\log R}{\sqrt R}.
\end{equation}
In particular this controls the regular parts simultaneously at all
retained poles, including $v_n$. No optimality is asserted.


\begin{thebibliography}{9}
\bibitem{DS} A. Douady, Characterization of a polynomial by its critical values, letter describing joint work with P. Sentenac, in J. Milnor and C. Tresser, \emph{On entropy and monotonicity for real cubic maps}, \href{https://www.math.stonybrook.edu/preprints/ims98-9.pdf}{Appendix A, Stony Brook IMS preprint 1998/9}.
\bibitem{DM} M. Dougherty and J. McCammond, \emph{Critical points, critical values, and a determinant identity for complex polynomials}, \href{https://arxiv.org/abs/1908.10477}{arXiv:1908.10477}.
\bibitem{E} A. Eremenko, \href{https://www.math.purdue.edu/~eremenko/Pdf/merom.pdf}{\emph{Real meromorphic functions with real critical points}}, manuscript dated 2 March 2023, pp.~1--2.
\bibitem{EY} A. Eremenko and P. Yuditskii, \href{https://www.math.purdue.edu/~eremenko/dvi/combs5.pdf}{\emph{Comb functions}}, manuscript dated 15 October 2011, Theorem 2 and the subsequent existence and uniqueness statement.
\bibitem{KK} P. Kargaev and E. Korotyaev, \emph{A priori estimates for conformal mappings on complex plane with parallel slits}, \href{https://arxiv.org/abs/math/0607814}{arXiv:math/0607814}.
\bibitem{Sem} G. Semmler, \emph{Complete interpolating sequences, the discrete Muckenhoupt condition, and conformal mapping}, \href{https://arxiv.org/abs/0708.2787}{arXiv:0708.2787}.
\end{thebibliography}
\end{document}